\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.80in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[bookmarks=false,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\pdftrailerid{}
\hypersetup{pdfcreator={},pdfproducer={},pdfauthor={},pdftitle={},pdfsubject={},pdfkeywords={}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\R}{\mathbb R}

\allowdisplaybreaks[2]
\protected\def\papersubtitle{\normalfont\itshape A Collisionless Gas Can Follow Any Infinite Binary Sequence}
\title[Poincaré's 1906 argument for asymptotic equilibrium]{Poincaré's 1906 Argument for Asymptotic Equilibrium\\
in Hamiltonian Dynamics Is Incorrect\\[5pt]{\papersubtitle}}
\author{\NoCaseChange{C. M. Hong}}
\address{Orchestration AI, Inc.}
\date{29 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25764246}{10.5281/zenodo.25764246}}
\begin{document}
\begin{abstract}
In 1906 Henri Poincaré argued that a one-dimensional collisionless gas in a fixed external field approaches equilibrium. The harmonic oscillator already disproves this conclusion. We show that even a strictly decreasing orbital period does not suffice. For any infinite binary sequence we construct a smooth, time-independent potential and a smooth initial density for which the same particles, carrying more than $99\%$ of the mass, follow the entire sequence. At time $t_j=2\pi\,10^{L+j^2}$, for a fixed positive integer $L$, they lie on the left if the $j$th bit is zero and on the right if it is one. Thus the mass on the right can fall below $1\%$ and rise above $99\%$ infinitely often, although every particle spends half of each period there. The potential is uniformly convex with curvature arbitrarily close to one. Poincaré's Fourier modes need not be periodic on the physical orbits. The function prescribing our frequencies also refutes an oscillatory integral estimate in his 1912 probability treatise and gives sharp bounds for decimal digit frequencies.
\end{abstract}
\maketitle

\section{Asymptotic equilibrium and the physical angle}
Does a one-dimensional collisionless gas approach equilibrium if every energy has a different orbital period? We answer this question by counting the particles in one half of a vessel. The historical issue is the inference from a decaying integral to a particle count in Poincaré's discussion of an external field \cite[p.~381]{P}.

For a one-dimensional Hamiltonian $H(x,p)=p^2/2+V(x)$, let $T(E)$ denote the least positive period at energy $E$. In a symmetric well, choose angle zero at the right turning point. Then
\[
 \vartheta(t)=\vartheta(0)+\Omega(E)t\pmod{2\pi},\qquad
 \Omega(E)=2\pi/T(E),\qquad x(t)>0\ \Longleftrightarrow\
 \cos\vartheta(t)>0 .
\]
By \emph{asymptotic equilibrium} we mean convergence of macroscopic particle counts to their orbital averages as $t\to\infty$. In particular, the fraction $M(t)$ in $x>0$ should tend to $1/2$. Its time average always tends to $1/2$ in our examples, since each orbit spends half its period on each side and bounded convergence applies. The instantaneous fraction can behave very differently.

\begin{theorem}\label{main}
Fix $0<\eta<1/2$, $\epsilon>0$ and any infinite binary sequence $(s_j)_{j\ge1}$. There exist an even $C^\infty$ potential $V$ on $\R$, a smooth probability density of compact support in phase space and a positive integer $L$ with the following properties. We have
\[
 V(0)=0,\qquad \inf_x V''(x)>0,\qquad \sup_x|V''(x)-1|<\epsilon,
\]
and the orbital period $T(E)$ is strictly decreasing on $(0,\infty)$. A single set of initial states of probability greater than $1-\eta$ satisfies, for every $j\ge1$,
\[
 (2s_j-1)x(t_j)>0,\qquad t_j=2\pi\,10^{L+j^2}.
\]
\end{theorem}

The potential and initial density are chosen once for the entire sequence. A zero means left and a one means right. We prove Theorem~\ref{main} in Section~3.

\begin{corollary}\label{alt}
Under the same curvature and period conditions one can have
\[
 \liminf_{t\to\infty}M(t)<\eta,\qquad \limsup_{t\to\infty}M(t)>1-\eta .
\]
\end{corollary}
\begin{proof}
Choose $s_j=1$ for odd $j$ and $0$ for even $j$. If the common set has mass $m>1-\eta$, then $M(t_j)\ge m$ for odd $j$ and $M(t_j)\le1-m$ for even $j$.
\end{proof}

In \S3 of his 1906 paper \cite[pp.~380--382]{P}, Poincaré unfolds reflections in an interval. After introducing an external force he writes, in his notation,
\[
 \omega^2+\theta(l)=\omega_0^2,\qquad
 l=\psi(\xi,\omega_0),\qquad \xi=\omega_0t+\xi_0 .
\]
For fixed nonzero integer $m$ he obtains decay of an integral with factor $\cos(m\xi+h)$. On p.~381, at the words \emph{Cela signifie que}, he proceeds to particle counts in a domain with a density independent of $\xi$.

In free motion the period in $\xi$ is twice the length of the vessel, hence $2\pi$ in Poincaré's units. With an external field an orbit returns after an increment $\omega_0T(E)$ of $\xi$. Its first physical Fourier mode has frequency $2\pi/(\omega_0T(E))$ in that variable. A fixed integer mode need not even take the same value after a return to the same state. The integration by parts can therefore be valid while the inference about particle counts fails.

Poincaré explicitly considers molecules that cannot reach both walls \cite[p.~382]{P}. For a fixed $\omega_0$ he describes their density as \emph{croissant à mesure qu'on se rapproche de la limite des deux régions}. It increases towards the boundary of the accessible region. The reciprocal-speed factor gives the correct residence time along an orbit. Convergence of an ensemble to that profile requires a separate argument.

The harmonic oscillator illustrates the distinction \cite{Ca,KT}. Take $V(x)=x^2/2$ and a smooth probability bump near $(1,0)$ supported in $x>0$. Put the walls beyond the occupied orbits. Since $x(t)=x(0)\cos t+p(0)\sin t$, we have $M(2k\pi)=1$ and $M((2k+1)\pi)=0$.

Zubarev \cite[p.~730, note~3]{Zu} cautioned that averaging over small cells still leaves mixing to be proved. Krylov's criticism, discussed by Kozlov and Treschev \cite[Russian ed., p.~400]{KT}, concerned entropy under a perturbation. The issue here is which modes represent observables on the orbits in a fixed field.

The same gap in the argument can arise for wall-to-wall trajectories, even though relaxation holds there. For $E>\max_{[a,b]}V$ one has
\[
 T_{\rm wall}(E)=\sqrt{2}\int_a^b(E-V(x))^{-1/2}\dd x,\qquad T_{\rm wall}'(E)<0 .
\]
With $V$ normalized to have minimum zero, $\omega_0T_{\rm wall}=2\int_a^b(1-V/E)^{-1/2}\dd x$ varies with $E$ for a continuous nonconstant potential. For physical modes $e^{ik\Omega(E)t}$, $k\ne0$, changing variables to $\Omega=2\pi/T_{\rm wall}$ gives decay by the Riemann--Lebesgue lemma for integrable amplitudes. For a smooth density supported in a compact energy band above threshold, approximation in the initial angle by trigonometric polynomials then gives relaxation of particle counts.

Kozlov \cite[pp.~239, 243]{Ko} noted the lack of a precise statement of phase equidistribution in Poincaré's paper and proved diffusion results under a nondegeneracy hypothesis. In one degree of freedom his condition (5.6) is $\dd\omega/\dd y\ne0$ on each invariant piece, with $y$ the action. Since $\dd E/\dd y=\Omega(E)$, this derivative is $\Omega(E)\Omega'(E)$ in our well. Theorem~\ref{main} shows that strict monotonicity alone cannot replace this condition.

Rioseco and Sarbach \cite{RS} prove mixing when $T'(E)\ne0$ almost everywhere. Moreno, Rioseco and Van Den Bosch \cite{MRV} also treat isolated degeneracy. Our period has derivative zero on a positive-measure set with empty interior. A nonatomic measure may have a Fourier transform that fails to vanish at infinity \cite{Ly}. Boos and Saussol \cite{BS} relate this issue to shear in dynamical systems. Here we realize the obstruction in a mechanical well and detect it by counting particles in one half of a vessel.

\section{The oscillatory integral and the common construction}
In \S234 of \emph{Calcul des probabilités}, Poincaré extends his reasoning about logarithms \emph{à toutes les fonctions continues} \cite[p.~316]{C}. He compares
\[
 S=\beta\sum_{k=1}^{1/\beta} F(\alpha\phi(\beta k)),\qquad
 J=\int_0^1 F(\alpha\phi(x))\dd x ,
\]
where $1/\beta$ is integral. On p.~317 he estimates $J$ by $O(1/\alpha)$ and takes small $1/\alpha$ and $(\alpha\beta)^2$ to suffice. We grant a smooth one-periodic $F$ of mean zero.

For $F(u)=\cos(2\pi u)$ the constant phase zero gives $J=1$. Even the strictly increasing phase $x^2$ gives $J=1/(4\sqrt{\alpha})+O(1/\alpha)$ by the Fresnel integral, with the tail bounded by integration by parts. The change of variables introduces a reciprocal derivative. For a smooth phase with $\inf\phi'>0$ and a periodic primitive $P$ of $F$, integration by parts gives
\[
 J=\frac1\alpha\left[\frac{P(\alpha\phi)}{\phi'}\right]_0^1
    +\frac1\alpha\int_0^1\frac{P(\alpha\phi)\phi''}{(\phi')^2}\dd x .
\]
The logarithm on Poincaré's example interval satisfies this extra condition. We now show that all decay can fail for a strictly increasing smooth phase.

Write $D_j=10^{-j^2}$, $A_j=D_j^{-1}$ for $j\ge1$. For arbitrary digits $d_j$ put $a_j=(d_j+1/2)/10$. We write $\|\cdot\|_{\R/\mathbb Z}$ for distance to the nearest integer.

\begin{lemma}\label{coding}
For each $0<\delta<1$ there are a compact $K\subset[0,1]$ of measure $1-\delta$ and a strictly increasing $C^\infty$ function $\phi:\R\to(0,1)$ such that $\{\phi'=0\}\cap[0,1]=K$ and
\[
 \sup_{x\in K}\|A_j\phi(x)-a_j\|_{\R/\mathbb Z}\le3D_{j+1}/D_j.
\]
For each integer $k\ge0$, $(1+|x|)^k\phi^{(k)}(x)$ is bounded on $\R$.
\end{lemma}
\begin{proof}
List the rationals with $q_1=0$ and $|q_i|\le i$. After the first term take the first unused eligible term of a fixed enumeration. Each rational is eventually eligible and has only finitely many predecessors. Let $\chi$ be a smooth step, zero on $(-\infty,0]$, one on $[1,\infty)$ and with positive derivative on $(0,1)$. For $0<\rho\le1$ put
\[
 w_i=\rho\,2^{1-i},\quad
 \phi(x)=\sum_{i\ge1} D_i\bigl(\chi((x-q_i)/w_i)+a_i\bigr),\quad
 U_\rho=\bigcup_{i\ge1}(q_i,q_i+w_i).
\]
The series lies strictly between zero and one since $2\sum D_i<1$. For $k\ge1$ the weighted derivative of each summand is bounded by
$\|\chi^{(k)}\|_\infty D_i(i+2)^k w_i^{-k}$, a summable sequence. The derivative is positive precisely on $U_\rho$, a dense open set. Hence $\phi$ is strictly increasing.

The measure of $[0,1]\cap U_\rho$ varies continuously from zero to one as $\rho$ runs from zero to one. Indeed the symmetric difference for two parameters has length at most $\sum_i2^{1-i}|\rho-\rho'|=2|\rho-\rho'|$, and the first interval covers $(0,1)$ at $\rho=1$. Choose this measure to be $\delta$ and set $K=[0,1]\setminus U_\rho$.

On $K$ every step is zero or one. After multiplication by $A_j$, all terms with $i<j$ are integers since $20a_i$ is integral and $j^2-i^2\ge3$. The current term equals $a_j$ modulo one. The tail is bounded by $2A_j D_{j+1}/(1-10^{-3})<3D_{j+1}/D_j$.
\end{proof}

For $\delta\le1/10$ and alternating digits $0,5$, the cosine on $K$ is alternately at least $1/2$ and at most $-1/2$. Even with the opposite sign everywhere else the integral has the prescribed sign and magnitude at least $(1-\delta)/2-\delta\ge7/20$. For $\alpha=A_j$ and $\beta=A_j^{-3}$ the grid error is $O(\alpha\beta)$ by the mean value theorem, so the sums fail to decay as well.

At least a fraction $1-\delta-A_j/N$ of the entries $\phi(i/N)$, $1\le i\le N$, have digit $d_j$ in position $j^2+1$. Indeed the cells meeting $K$ cover length at least $1-\delta$. If a right endpoint has the wrong digit, $A_j\phi$ must cross an upper boundary $m+(d_j+1)/10$ between a point of $K$ in that cell and the endpoint. Since $0\le \phi\le1$, there are at most $A_j$ such boundaries. Monotonicity prevents two cells from crossing the same one.

\section{Realization by a uniformly convex potential}
\begin{proof}[Proof of Theorem~\ref{main}]
Choose a smooth probability density $h$ compactly supported in $(1,2)$ and take $0<\delta<1$ with $\delta\|h\|_\infty<\eta$. Apply Lemma~\ref{coding} with $d_j=5(1-s_j)$, so the digit is $0$ for right and $5$ for left.

For a large positive integer $L$ set $\lambda=10^{-L}$ and prescribe
\[
 \Omega(E)=1+\lambda\phi(E-1),\qquad T(E)=2\pi/\Omega(E).
\]
This is a positive strictly decreasing period. Use Abel inversion for an even well \cite{Ab}. Its right turning point is
\begin{equation}\label{turn}
 X(E)=\frac1{2\sqrt2\,\pi}\int_0^E\frac{T(s)}{\sqrt{E-s}}\dd s
 =\sqrt{2E}\,B(E),\qquad
 B(E)=\frac12\int_0^1\frac{(1-r)^{-1/2}}{\Omega(rE)}\dd r .
\end{equation}
Since $\phi$ is bounded on $\R$, for small $\lambda$ we have $\Omega\ge1/2$ on $\R$. The last integral in \eqref{turn} defines $B$ on both sides of zero. Lemma~\ref{coding} and the chain rule give, uniformly for $s\ge0$,
\[
 |g(s)-1|+s|g'(s)|+s^2|g''(s)|=O(\lambda),\qquad g=1/\Omega .
\]
Integrating these bounds at $s=rE$ against the weight in \eqref{turn} gives
\[
 |B-1|+E|B'|+E^2|B''|=O(\lambda).
\]
Differentiation is justified locally to every order by the integrable weight. Differentiating $X(E)=\sqrt{2E}\,B(E)$ gives
\[
\begin{aligned}
  \sqrt{2E}\,X'(E)&=B+2EB'=1+O(\lambda),\\
  -(2E)^{3/2}X''(E)&=B-4EB'-4E^2B''=1+O(\lambda).
\end{aligned}
\]
Hence $X$ increases from zero onto $[0,\infty)$. Define $V$ as its inverse on the positive axis and reflect evenly. Near zero the smooth odd function $y\mapsto y B(y^2/2)$ has positive derivative at zero. Half the square of its local inverse gives $V$, proving smoothness there. Elsewhere $V''=-X''/(X')^3=1+O(\lambda)$, uniformly. Increasing $L$ gives the required curvature bounds.

To check the normalization, let $k(s)=s^{-1/2}$ for $s>0$ and use one-sided convolution. The beta integral gives $k*k=\pi$. Thus \eqref{turn} yields
\[
 (k*X)(E)=\frac1{2\sqrt2}\int_0^E T(s)\dd s.
\]
Since $X(0)=0$ and $X'=O(E^{-1/2})$ near zero, Fubini gives $(k*X)(E)=\int_0^E(k*X')(v)\dd v$. Substitution $s=vr$ in $k*X'$ gives continuity for $v>0$ by domination on compact positive energy intervals by a multiple of $[r(1-r)]^{-1/2}$. Differentiating at $E>0$ gives the full mechanical period
\[
 4\int_0^{X(E)}\frac{\dd x}{\sqrt{2(E-V(x))}}
 =2\sqrt2\,(k*X')(E)=T(E).
\]

Start with density $h(E)b_0(\vartheta)\dd E\dd\vartheta$, where $b_0$ is a smooth probability density on the angle circle supported in $|\vartheta|<\pi/10$. The coordinates are smooth on the occupied annulus. Indeed the turning point section is transverse to the Hamiltonian flow there, and time along the orbit modulo $T(E)$ parameterizes each level once. The absolute Jacobian in $(E,\text{time})$ is one, since contraction of area with the Hamiltonian vector field gives $\dd H$. Thus $\dd x\dd p=\dd E\dd\vartheta/\Omega(E)$ and the initial density is smooth with compact support.

At time $t_j$ the orbit has advanced $10^{L+j^2}+A_j\phi(E-1)$ turns. For $E\in1+K$ the second term is within $3/1000$ of $a_j$ modulo one. The initial angle contributes less than $1/20$ of a turn, and $a_j$ lies $1/20$ of a turn from the chosen turning point. Their total error is less than $1/20+3/1000+1/20<1/4$ of a turn. Hence every state in the support with $E\in1+K$ follows the entire sequence. Their probability is at least $1-\delta\|h\|_\infty>1-\eta$. Fixed walls beyond the occupied orbits do not affect the motion.
\end{proof}

\section{Sharp digit frequencies}
Franel disproved Poincaré's conjecture for logarithm tables. As Thorp and Whitley \cite[p.~233]{TW} explain, the proportion of even digits in a fixed column of $\log_{10}1,\ldots,\log_{10}n$ has no limit. Here the column moves and the domain $[0,1]$ stays fixed. We ask how much of a digit's frequency can be prescribed when the measure of the critical set is fixed.

For any $h\in L^1[0,1]$ the pushforward of $h\,1_{[0,1]\setminus K}\dd x$ by $\phi$ has an integrable density. Change variables on each open component of $(0,1)\setminus K$ and sum, bounding the sum of the $L^1$ norms by $\int_{[0,1]\setminus K}|h|$. By the Riemann--Lebesgue lemma and trigonometric polynomial approximation, each continuous one-periodic $F$ satisfies
\begin{equation}\label{split}
 \int_0^1 h(x)F(A_j\phi(x))\dd x =
 F(a_j)\int_Kh\dd x + \int_0^1 F(u)\dd u\int_{[0,1]\setminus K}h\dd x+o(1).
\end{equation}
On $K$ this uses uniform continuity. For interval indicators on the circle the same holds if all $a_j$ stay a fixed distance from the boundary. On these components use continuous upper and lower approximations, first for nonnegative $h$.

\begin{theorem}\label{table}
Let $\phi$ and $K$ be as in Lemma~\ref{coding}, and let $N_j$ be positive integers with $A_j/N_j\to0$. In the entries $\phi(k/N_j)$, $1\le k\le N_j$, the fraction with digit $r$ in decimal position $j^2+1$ is
\[
 \frac{\delta}{10}+(1-\delta)\mathbf1_{\{r=d_j\}}+o(1).
\]
Use the expansion ending in zeros at a terminating decimal. For $d_j$ alternating between $0$ and $5$, the integral and the grid average of $\cos(2\pi A_j\phi)$ have subsequential limits $\pm(1-\delta)\cos(\pi/10)$.
\end{theorem}
\begin{proof}
Use \eqref{split} with $h=1$ and the indicator of $[r/10,(r+1)/10)$ modulo one. The centers are at least $1/20$ from its boundary. Both this test and the cosine, composed with $A_j\phi$, have total variation $O(A_j)$ by monotonicity of $\phi$. On each grid cell bound the quadrature error by its length times the variation there. The total error is $O(A_j/N_j)$.
\end{proof}

The digit frequencies are extremal at fixed critical-set measure. For any strictly increasing $C^1$ function on $[0,1]$ with $|\{\phi'=0\}|=1-\delta$, the limiting lower and upper frequencies of a digit lie in $[\delta/10,1-9\delta/10]$ along any such grids. In fact the open set where $\phi'>0$ contributes $\delta/10+o(1)$ to the integral by the same change of variables. The remaining contribution is between zero and $1-\delta$, and the total variation estimate still applies to the whole grid. Alternation between any two digits realizes both endpoints for either of them.

The pushforward of $1_K\dd x$ is nonatomic by strict increase. It is singular since the length of $\phi(K)$ is $\int_K\phi'\dd x=0$. Its Fourier transform fails to decay along the selected frequencies. The same set of critical points controls the oscillation of the particle count.

To see this, let $m=\int_{1+K} h(E)\dd E$ be the mass of the common set in the proof of Theorem~\ref{main}. For a displacement of $u$ turns, the fraction of the initial angular distribution on the right is
\[
 F(u)=\int b_0(\vartheta)\mathbf1_{\{\cos(\vartheta+2\pi u)>0\}}\dd\vartheta .
\]
This continuous function has mean $1/2$, since each angle spends half a turn on the right. The support of $b_0$ gives $F(1/20)=1$ and $F(11/20)=0$, so $F(a_j)=s_j$. Applying \eqref{split} with weight $h(1+x)$ yields
\[
 M(t_j)=\frac{1-m}{2}+m s_j+o(1).
\]
When both bits occur infinitely often, the two subsequential limits differ by exactly $m$. The particles outside the common set contribute equally to both limits.

\clearpage
\section{Formal verification}
The Lean~4.28.0 archive accompanies this paper in Zenodo record \href{https://doi.org/10.5281/zenodo.25764246}{10.5281/zenodo.25764246}. The archive filename is
\begin{center}
\footnotesize\texttt{Poincares\_1906\_Argument\_for\_Asymptotic\_Equilibrium\_in\_Hamiltonian\_Dynamics\_Is\_Incorrect.zip}
\end{center}
It includes the paper, source files, build instructions and axiom reports for 44 declarations and five supplementary checks. The main results in \texttt{Papers.lean} are listed below.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Result checked in Lean\\
\midrule
\texttt{Well.failure} & Nonconvergence for the harmonic oscillator\\
\texttt{Phase.prescribed} & Smooth strictly increasing phase with prescribed digits\\
\texttt{Phase.oscillation} & Nonconvergence of the cosine integrals\\
\texttt{Grid.columns} & Finite lower bound for the chosen digit\\
\texttt{Phase.follows} & Common probability bound for any sequence of sides\\
\texttt{Phase.alternating} & Nonconvergence of the mass in angular coordinates\\
\texttt{Well.inverseBound} & Curvature estimate given normalized derivative bounds\\
\bottomrule
\end{tabular}
\end{center}

The formal construction takes the total length of the transition intervals to be at most $\delta$. This suffices for the angular argument and the finite grid bound. The choice of widths giving exceptional measure exactly $\delta$, the weighted derivative bounds and the sharp limits in Section~4 are paper proofs. The mechanical realization in Section~3, including Abel inversion and construction of a smooth density in physical coordinates, is also proved on paper.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}